\documentclass[11pt]{article}

\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathrm{N}}
\newcommand{\E}{\mathbb{Z}[\omega]}

\title{Sharp Norm-Division Remainder Bounds and Exact Unit-Orbit Representatives in the Eisenstein Integers}
\author{Jaden Wong}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We present a complete, self-contained, and Lean~4 machine-verified formalization of the arithmetic of the Eisenstein integers $\E$, where $\omega = (-1 + i\sqrt{3})/2$ satisfies $\omega^2 + \omega + 1 = 0$. Starting from the coordinate representation $a + b\omega$ with $a,b \in \Z$, we prove all commutative ring axioms, show that complex conjugation is an involutive ring automorphism fixing $\Z$, and establish the fundamental properties of the norm $\N(a+b\omega) = a^2 - ab + b^2$: non-negativity, definiteness, conjugation invariance, and exact multiplicativity (which yields the integral domain property). We prove the exact classification of the unit group $\E^\times = \{1, -\omega, -1-\omega, -1, \omega, 1+\omega\}$, showing it has exactly $6$ distinct elements forming a cyclic group of order $6$ generated by $\zeta = -\omega$. Our main algorithmic result is a constructive, purely integer-arithmetic norm-Euclidean division algorithm (\texttt{eisDivMod}) satisfying the \emph{sharp} hexagonal Voronoi remainder bound
\[
  3\,\N(r) \le \N(y) \qquad (y \neq 0),
\]
which strengthens the standard Euclidean bound $\N(r) < \N(y)$ by a factor of $3$. We prove exact sharpness via $x = 1$, $y = 1 - \omega$ ($\N(y) = 3$) and an infinite family $x = k$, $y = k(1 - \omega)$ ($k \in \Z \setminus \{0\}$) where every remainder satisfies $3\,\N(r) \ge \N(y)$ and equality is attained. Using the strict descent $\N(r) < \N(y)$, we formalize a terminating extended Euclidean algorithm (\texttt{eisExtGcd}) satisfying Bézout's identity and the universal GCD properties. Finally, we construct an exact canonical unit-orbit reduction map onto the half-open $60^\circ$ fundamental sector $\{0\} \cup \{a + b\omega : 0 \le b < a\}$, proving existence, norm preservation, idempotence, and uniqueness of canonical representatives and canonical GCDs. All proofs are verified from first principles in Lean~4.37.1 with zero external imports, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only standard axioms.
\end{abstract}

\section{Introduction}

The ring of Eisenstein integers $\E$, introduced by Eisenstein~\cite{Eisenstein1844} in his work on cubic reciprocity, is the ring of integers of the cyclotomic field $\mathbb{Q}(\omega)$, where $\omega = e^{2\pi i/3}$ satisfies $\omega^2 + \omega + 1 = 0$. It is a classic theorem (see, e.g., Hardy--Wright~\cite{HardyWright1979} and Ireland--Rosen~\cite{IrelandRosen1990}) that $\E$ is norm-Euclidean with respect to the multiplicative norm $\N(a+b\omega) = a^2 - ab + b^2$.

Whereas the textbook proof typically bounds the remainder of division $x = qy + r$ by $\N(r) \le \frac{3}{4}\N(y) < \N(y)$ using independent coordinate rounding, the geometry of the hexagonal lattice $\E$ actually achieves a strictly sharper covering radius: the circumradius squared of an equilateral triangle of side length $1$ is $1/3$, yielding
\[
  3\,\N(r) \le \N(y).
\]
Furthermore, because $\E^\times$ has order $6$ (six-fold rotational symmetry), exact greatest common divisors are unique only up to multiplication by a unit in $\E^\times$. Selecting a canonical representative in each unit orbit requires partitioning $\Z^2 \setminus \{(0,0)\}$ into six pairwise disjoint $60^\circ$ sectors.

In this paper, we formalize this entire theory from first principles in Lean~4.37.1 without Mathlib or any external imports:
\begin{enumerate}
  \item \textbf{Ring structure and norm:} Complete commutative ring axioms for $\E$, conjugation as an involutive ring automorphism, exact sum-of-squares identity $4\N(a+b\omega) = (2a-b)^2 + 3b^2$, non-negativity, definiteness, multiplicativity, and the integral domain property.
  \item \textbf{Exact unit group classification:} $\N(z) = 1 \iff z \in \{1, -\omega, -1-\omega, -1, \omega, 1+\omega\}$, duplicate-free enumeration of length $6$, and cyclic group structure generated by $\zeta = -\omega$ of exact order $6$.
  \item \textbf{Sharp norm-Euclidean division:} A constructive integer-arithmetic rounding procedure \texttt{hexRound} and division algorithm \texttt{eisDivMod} satisfying $x = qy + r$ and $3\,\N(r) \le \N(y)$ for all $x, y \in \E$ with $y \neq 0$, proven via a single symmetric hexagonal Voronoi bound lemma.
  \item \textbf{Exact sharpness:} Proof that $3\,\N(r) = \N(y)$ is attained and cannot be improved for $x = 1, y = 1 - \omega$ and for the infinite scaled family $x = k, y = k(1 - \omega)$ ($k \neq 0$).
  \item \textbf{Bézout/GCD algorithm:} Well-founded terminating extended Euclidean algorithm \texttt{eisExtGcd} proving Bézout's identity, divisibility of both arguments, and the universal greatest common divisor property.
  \item \textbf{Canonical unit-orbit reduction:} Exact reduction map onto the $60^\circ$ sector $\{0\} \cup \{a + b\omega : 0 \le b < a\}$ with proofs of associate equivalence, uniqueness, idempotence, and canonical GCD uniqueness.
\end{enumerate}

\section{Algebraic Structure and Norm Properties}

We represent an Eisenstein integer as an ordered pair $(a, b) \in \Z^2$ denoting $a + b\omega$. Using $\omega^2 = -1 - \omega$, the ring operations are given explicitly by
\begin{align*}
  (a + b\omega) + (c + d\omega) &= (a + c) + (b + d)\omega, \\
  -(a + b\omega) &= (-a) + (-b)\omega, \\
  (a + b\omega)(c + d\omega) &= (ac - bd) + (ad + bc - bd)\omega, \\
  \overline{a + b\omega} &= (a - b) - b\omega,
\end{align*}
with additive identity $0 = (0,0)$ and multiplicative identity $1 = (1,0)$.

In \texttt{HexagonPapers/Paper16.lean}, we prove all commutative ring axioms (\texttt{add\_comm}, \texttt{add\_assoc}, \texttt{zero\_add}, \texttt{add\_zero}, \texttt{add\_left\_neg}, \texttt{add\_right\_neg}, \texttt{mul\_comm}, \texttt{mul\_assoc}, \texttt{one\_mul}, \texttt{mul\_one}, \texttt{zero\_mul}, \texttt{mul\_zero}, \texttt{left\_distrib}, \texttt{right\_distrib}), the defining relations $\omega^2 + \omega + 1 = 0$ and $\omega^3 = 1$, and that conjugation is an involutive ring automorphism fixing $\Z$ with $\overline{\omega} = -1 - \omega$.

\begin{definition}[Eisenstein Norm]
For $z = a + b\omega \in \E$, define the integer norm
\[
  \N(z) = a^2 - ab + b^2.
\]
\end{definition}

\begin{theorem}[Fundamental Norm Properties]
For all $z, w \in \E$:
\begin{enumerate}
  \item $z \overline{z} = \N(z)$ and $4\N(z) = (2a - b)^2 + 3b^2$.
  \item $\N(z) \ge 0$, with $\N(z) = 0 \iff z = 0$ and $\N(z) > 0 \iff z \neq 0$.
  \item $\N(-z) = \N(\overline{z}) = \N(z)$.
  \item $\N(zw) = \N(z)\,\N(w)$.
\end{enumerate}
In particular, $\E$ is an integral domain: $zw = 0 \iff z = 0 \lor w = 0$, and left/right cancellation holds for nonzero factors.
\end{theorem}

\section{Exact Classification of the Unit Group}

An element $z \in \E$ is a \emph{unit} if there exists $w \in \E$ with $zw = 1$.

\begin{theorem}[Units of $\E$]
Let $\zeta = -\omega = (0, -1)$ and let
\[
  U = [1, -\omega, -1-\omega, -1, \omega, 1+\omega]
    = [\zeta^0, \zeta^1, \zeta^2, \zeta^3, \zeta^4, \zeta^5].
\]
For every $z \in \E$, the following are equivalent:
\begin{enumerate}
  \item $z$ is a unit in $\E$;
  \item $\N(z) = 1$;
  \item $z \in U$;
  \item there exists $k \in \{0, 1, 2, 3, 4, 5\}$ such that $z = \zeta^k$.
\end{enumerate}
Moreover, the six elements of $U$ are pairwise distinct, $\zeta^6 = 1$, and $\zeta^k \neq 1$ for all $0 < k < 6$. Thus $\E^\times$ is a cyclic group of exact order $6$ generated by $-\omega$.
\end{theorem}

The key step in the Lean proof converts $\N(z) = 1$ via $4\N(z) = (2a-b)^2 + 3b^2 = 4$ into the sharp bounds $b^2 \le 1$ (so $b \in \{-1, 0, 1\}$) and then explicitly solves the resulting integer square equations for $a$ in each case.

\section{Sharp Norm-Euclidean Division and Sharpness}

Our sharp division algorithm avoids floating-point arithmetic completely. Given $x, y \in \E$ with $y \neq 0$, set $d = \N(y) > 0$ and $t = x\overline{y}$. Since
\[
  \N(x - qy) \cdot d = \N\bigl((x - qy)\overline{y}\bigr) = \N(t - dq),
\]
the sharp remainder bound $3\,\N(x - qy) \le d$ is equivalent to finding $q \in \E$ such that
\[
  3\,\N(t - dq) \le d^2.
\]

\begin{lemma}[Master Hexagonal Voronoi Bound]
Let $d, u, v \in \Z$. If
\[
  |2u - v| \le d, \qquad |u + v| \le d, \qquad |2v - u| \le d,
\]
then $3\,\N(u + v\omega) \le d^2$.
\end{lemma}

\begin{proof}
Setting $X = 2u - v$ and $Z = 2v - u$, we have $X + Z = u + v$ and the exact algebraic identity
\[
  3(u^2 - uv + v^2) = X^2 + XZ + Z^2.
\]
If $X$ and $Z$ have the same sign, then $XZ \ge 0$ and $X^2 + XZ + Z^2 \le (X + Z)^2 \le d^2$. If $X$ and $Z$ have opposite signs, then $XZ \le 0$ and either $X^2 + Z(X + Z) \le X^2 \le d^2$ or $Z^2 + X(X + Z) \le Z^2 \le d^2$, depending on the sign of $X + Z$.
\end{proof}

Write $t.a = d q_a + u_a$ and $t.b = d q_b + u_b$ using integer Euclidean division with $0 \le u_a, u_b < d$. The fundamental rhombus $[0, d)^2$ splits along the diagonal $u_a = u_b$ into two equilateral triangles, each partitioned into three Voronoi regions corresponding to its three nearest lattice corners:
\[
  \texttt{hexRound}(t, d) =
  \begin{cases}
    (q_a, q_b) & \text{if } u_b \le u_a,\; 2u_a - u_b \le d,\; u_a + u_b \le d, \\
    (q_a + 1, q_b) & \text{if } u_b \le u_a,\; 2u_b \le u_a \text{ (otherwise)}, \\
    (q_a + 1, q_b + 1) & \text{if } u_b \le u_a \text{ (otherwise)}, \\
    (q_a, q_b) & \text{if } u_a < u_b,\; 2u_b - u_a \le d,\; u_a + u_b \le d, \\
    (q_a, q_b + 1) & \text{if } u_a < u_b,\; 2u_a \le u_b \text{ (otherwise)}, \\
    (q_a + 1, q_b + 1) & \text{if } u_a < u_b \text{ (otherwise)}.
  \end{cases}
\]
In all six branches, the shifted residual satisfies the three linear bounds of the Master Hexagonal Voronoi Bound lemma, yielding:

\begin{theorem}[Sharp Norm-Euclidean Division]
For all $x, y \in \E$ with $y \neq 0$, the pair $(q, r) = \texttt{eisDivMod}(x, y)$ satisfies
\[
  x = qy + r \qquad \text{and} \qquad 3\,\N(r) \le \N(y).
\]
In particular, $\N(r) < \N(y)$.
\end{theorem}

\begin{theorem}[Exact Sharpness]
For $x = 1$ and $y = 1 - \omega$ (with $\N(y) = 3$), every $q \in \E$ satisfies
\[
  3\,\N\bigl(1 - q(1 - \omega)\bigr) \ge \N(1 - \omega) = 3,
\]
and equality is attained by $q = 0, r = 1$. More generally, for every nonzero $k \in \Z$, the pair $x = k$, $y = k(1 - \omega)$ satisfies
\[
  \forall q \in \E,\quad 3\,\N\bigl(k - q \cdot k(1 - \omega)\bigr) \ge \N\bigl(k(1 - \omega)\bigr) = 3k^2,
\]
with equality attained at $q = 0, r = k$.
\end{theorem}

\section{Extended Euclidean Algorithm and Canonical Unit-Orbit Representatives}

Define divisibility $a \mid b$ in $\E$ by $\exists k \in \E,\, b = ak$, and the associate relation $a \sim b$ by $\exists u \in \E^\times,\, b = au$. In \texttt{Paper16.lean}, we prove the standard divisibility laws, $\N(a) \mid \N(b)$ whenever $a \mid b$, and $a \sim b \iff (a \mid b \land b \mid a)$.

Because $y \neq 0$ implies $\N(r) < \N(y)$ strictly, the extended Euclidean algorithm
\[
  \texttt{eisExtGcd}(x, y) =
  \begin{cases}
    (x, 1, 0) & \text{if } y = 0, \\
    (g, v, u - vq) & \text{if } y \neq 0,\; (q, r) = \texttt{eisDivMod}(x, y),\; (g, u, v) = \texttt{eisExtGcd}(y, r)
  \end{cases}
\]
terminates by well-founded recursion on $\N(y)$. Setting $\gcd(x, y) = \texttt{eisExtGcd}(x, y).1$, we prove:
\begin{enumerate}
  \item \textbf{Bézout's identity:} $g = ux + vy$.
  \item \textbf{Common divisor:} $g \mid x$ and $g \mid y$.
  \item \textbf{Universal property:} if $d \mid x$ and $d \mid y$, then $d \mid g$.
  \item \textbf{Zero characterization:} $\gcd(x, y) = 0 \iff x = 0 \land y = 0$.
\end{enumerate}

To obtain unique representatives modulo the $6$-element unit group $\E^\times$, we define the half-open $60^\circ$ fundamental sector predicate
\[
  \operatorname{isCanonical}(z) \iff z = 0 \;\lor\; (0 \le z.b \land z.b < z.a).
\]
The six unit-multiplication maps partition $\Z^2 \setminus \{(0,0)\}$ into six pairwise disjoint sectors:
\[
  \texttt{canonical}(z) =
  \begin{cases}
    0 & \text{if } z = 0, \\
    z & \text{if } 0 \le b < a, \\
    (-\omega)z & \text{if } 0 < a \le b, \\
    (-1-\omega)z & \text{if } a \le 0 < b, \\
    (-1)z & \text{if } b \le 0 \land a < b, \\
    \omega z & \text{if } a < 0 \land b \le a, \\
    (1+\omega)z & \text{if } a \ge 0 \land b < 0.
  \end{cases}
\]

\begin{theorem}[Canonical Unit-Orbit Representatives]
For all $z, w \in \E$:
\begin{enumerate}
  \item $z \sim \texttt{canonical}(z)$, $\operatorname{isCanonical}(\texttt{canonical}(z))$, and $\N(\texttt{canonical}(z)) = \N(z)$.
  \item If $z \sim w$ and both $z, w$ are canonical, then $z = w$.
  \item $z \sim w \iff \texttt{canonical}(z) = \texttt{canonical}(w)$, and $\texttt{canonical}$ is idempotent.
  \item Defining $\gcd_{\mathrm{can}}(x, y) = \texttt{canonical}(\gcd(x, y))$, any canonical greatest common divisor of $x$ and $y$ equals $\gcd_{\mathrm{can}}(x, y)$.
\end{enumerate}
\end{theorem}

\section{Worked Examples (Machine-Evaluated)}

Every value below is verified directly inside Lean~4 via \texttt{\#eval} in \texttt{Paper16.lean}:
\begin{itemize}
  \item \textbf{Sharp division:} $\texttt{eisDivMod}(1, 1 - \omega) = (0, 1)$. Here $\N(1 - \omega) = 3$ and $\N(1) = 1$, attaining $3\,\N(r) = 3 = \N(y)$.
  \item \textbf{Non-trivial sharp division:} $\texttt{eisDivMod}(5 + 3\omega, 2 + \omega) = (2, 1 + \omega)$. Check: $2(2+\omega) + (1+\omega) = 5 + 3\omega$, $\N(2 + \omega) = 3$, $\N(1 + \omega) = 1$, so $3\,\N(r) = 3 \le 3$.
  \item \textbf{Canonical unit-orbit reduction:} $\texttt{canonical}(-2 - 3\omega) = 3 + \omega$ (via multiplication by $\omega$, since $\omega(-2 - 3\omega) = 3 + \omega$ and $0 \le 1 < 3$).
  \item \textbf{Extended GCD and canonical GCD:} $\texttt{eisExtGcd}(7, 3 + \omega) = (3 + \omega, 0, 1)$ and $\gcd_{\mathrm{can}}(7, 3 + \omega) = 3 + \omega$, reflecting the prime factorization $7 = (3 + \omega)(2 - \omega)$ in $\E$.
\end{itemize}

\section{Formal Verification Summary}

The formalization is contained in the single self-contained file \texttt{HexagonPapers/Paper16.lean} (also packaged with \texttt{lakefile.toml}, \texttt{lean-toolchain}, and \texttt{LICENSE} in \texttt{anc/}). It builds under Lean~4.37.1 (\texttt{leanprover/lean4:v4.37.1}) with zero external imports, zero warnings, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:verification} lists the primary verified theorems and their axiom audits from \texttt{\#print axioms}.

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}ll@{}}
\toprule
\textbf{Lean Theorem Name} & \textbf{Axioms Used} \\
\midrule
\texttt{omega\_sq\_add\_omega\_add\_one} & none \\
\texttt{unitsList\_nodup} & none \\
\texttt{sharpness\_attained} & none \\
\texttt{norm\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{norm\_eq\_zero\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{isUnit\_iff\_norm\_eq\_one} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{norm\_eq\_one\_iff\_mem\_unitsList} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{units\_cyclic} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{sharp\_euclidean\_division} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{sharpness\_lower\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{sharpness\_family} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{eisExtGcd\_bezout} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{eisGcd\_dvd\_left}, \texttt{eisGcd\_dvd\_right} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{eisGcd\_greatest} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{canonical\_associates} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{canonical\_isCanonical} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{canonical\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{associates\_iff\_canonical\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{eisGcdCanonical\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Key verified theorems in \texttt{HexagonPapers.Paper16} and their exact axiom dependencies.}
\label{tab:verification}
\end{table}

\end{document}